\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,microtype}
\usepackage[a4paper,left=26mm,right=26mm,top=22mm,bottom=23mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{fancyhdr}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\Prob}{\mathbb P}
\hypersetup{pdftitle={Toward an end-to-end Lean proof of Bernoulli mean exceedance for eight equal exceptional weights},pdfauthor={Robert Barritz}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{18}{21}\selectfont\bfseries Toward an end-to-end Lean proof of Bernoulli mean exceedance for eight equal exceptional weights\par}
\vspace{0.7em}
Robert Barritz\par
{\small Prepared with substantive AI assistance\par}
\vspace{0.4em}
{\small Preprint \textperiodcentered\ Version 1 \textperiodcentered\ 1 December 2026\par}
\end{center}

\begin{abstract}
The mean-exceedance inequality for eight equal exceptional Bernoulli weights has a written candidate proof and a Lean reduction to a finite premise. Batch 007 records accepted evidence for 99 ordinary multiplicities and 480,600 retained endpoints. Private records of two Lean runs report exact specializations of the finite premise at ten multiplicities and 7,000 retained endpoints. The last run combined $n=2,3,16,64$ and applied the historical $n=64$ proof to the declaration used by the conditional reduction. Final validation of the saved census evidence (Gate C) and joint assembly and audit of the original-weight proof (Gate D) are pending.
\end{abstract}
\noindent\textbf{Assurance status.}
The original-weight result remains a provisional candidate, supported by the published written argument, the conditional Lean reduction and the saved finite-unit evidence. Final census validation is pending. The combined proof still needs to be built from source and checked in one Lean environment with the finite premise discharged. The $n=64$ branch now discharges that finite hypothesis for one multiplicity. No qualified human mathematical examination of this manuscript is recorded.

\section{The result to be checked}

Milojevi\'c and Sudakov conjecture that a sum of independent Bernoulli$(p)$ variables with positive weights summing to one meets or exceeds its mean with probability at least $p$ for $0\le p\le1/3$ \cite{ms}. We consider eight weights of one value and $n$ of another, in either order. The earlier K8 paper gives a written candidate proof \cite{k8}. The companion Lean methods paper gives a conditional reduction and reports a joint audit of the finite units at $n=80$ and $99$, totaling 23,417 retained endpoints \cite{methods}. The reduction uses a minimizing weight vector to select a rational bias and a completed winning event contained in the original event. The probability bound at the selected bias propagates to the original bias while the original event stays fixed. This paper records progress toward supplying the finite premise for that reduction. Tomar's certification of a separate probability bound illustrates the use of exact rational certificates in Lean \cite{tomar}.

\medskip
\noindent\textbf{Target statement (candidate).}
Let $n\ge1$ be an integer, let $a,b\ge0$ satisfy $8a+nb=1$, and let $Y\sim\Bin(8,p)$ and $X\sim\Bin(n,p)$ be independent. The intended bounds are
\begin{align*}
  \Prob(aY+bX>p)&\ge p &&(0<p<1/3),\\
  \Prob(aY+bX\ge p)&\ge p &&(0\le p\le1/3).
\end{align*}
The finite inequalities used to start propagation have strict probability bounds. The target probability bounds displayed above are weak. The strict-event bound cannot extend to $p=1/3$. At $a=0$, $n=3$, the strict event then has probability $7/27$.

For a Boolean vector $x\in\{0,1\}^{8+n}$ write $i(x)$ and $j(x)$ for the numbers of ones in the first and second classes. The coordinate form sums the mass
\[
 p^{i(x)+j(x)}(1-p)^{8+n-i(x)-j(x)}
\]
over vectors whose score $ai(x)+bj(x)$ satisfies the corresponding threshold. Grouping by $(i,j)$ gives the count form, whose mass at $(i,j)$ has the additional factor $\binom8i\binom nj$. The supplement identifies where to find the corresponding definitions in the published conditional development.

\clearpage
\section{The interface between the finite and real problems}

Fix an original bias $\alpha$ in $(0,1/3)$. Let $\mathcal D$ be the family of all subsets whose original weight is at most $\alpha$. If a coordinate has weight greater than $\alpha$, its success alone yields the lower bound. Otherwise every singleton is losing, so the maximum over losing sets is at least $1/(8+n)$ for every normalized candidate vector. The capacity problem minimizes the maximum weight of a losing set over normalized nonnegative weights. Averaging over permutations within each class gives a minimizer constant on both classes. Writing $x$ for its first-class mass reduces the objective to a maximum of affine rows in $x\in[0,1]$. The sum over a losing set with class counts $(i,j)$ is $(i/8)x+(j/n)(1-x)$. The selector first checks for endpoint minimizers. At the selected leftmost interior minimizer an active negative-slope row and an active nonnegative-slope row meet. Their equality yields rational weights \cite[Lemma~1]{methods}.

Let $w_*$ be the selected minimizer and $t$ its maximum on $\mathcal D$. Complete the losing family to $\mathcal C=\{S:w_*(S)\le t\}$. Since $\mathcal D\subseteq\mathcal C$, taking complements gives $\mathcal C^c\subseteq E=\mathcal D^c$. Completion raises the objective weakly at every point and $w_*$ still attains $t$. Completion adds no minimizers, so the same endpoint-priority rule still selects $w_*$. The rows used to certify the selection remain tight. The completed endpoint thus uses this witness and bias $t$.

The original weights are feasible in the minimization, so $0<t\le\alpha<1$. The event $E$ is increasing under adding coordinates because the original weights are nonnegative. With $\Prob_u$ denoting the product law of bias $u$, the transfer is
\[
 \Prob_t(\mathcal C^c)\ge t
 \quad\Longrightarrow\quad \Prob_t(E)\ge t
 \quad\Longrightarrow\quad \Prob_\alpha(E)\ge\alpha .
\]
The first implication uses containment. The second uses fixed-event propagation for an increasing event \cite[\S3]{methods}. The threshold in $E$ remains $\alpha$ as the sampling bias varies. A retained key supplies the stronger seed $\Prob_t(\mathcal C^c)>t$.

The weak event contains the strict event at interior biases and the bound is immediate at bias zero. By finite support, every $u<1/3$ sufficiently close to $1/3$ exceeds every attainable score below $1/3$. Thus a score greater than $u$ is at least $1/3$. Continuity of the probability of that fixed weak event gives the upper endpoint \cite[\S4]{methods}.

The conditional proof covers both zero-weight faces. With all mass on the ordinary class it uses finite face certificates for $n\le99$ and the large-$n$ bound thereafter. With all mass on the exceptional class it evaluates the eight-trial tails directly. In the interior write $(A,B,s)$ for the coprime positive weight pair and integer threshold, with $M=8A+nB$ and $t=s/M$. The analytic bounds cover all interior cases at $n\ge100$ and the interior range $8\le n\le99$, $A\ge B$, $8s\le M$. The remaining selected keys lie in the retained finite set \cite[\S4, Table~1]{methods}. Its enumeration uses bounds from the two active rows and can include extra keys \cite[Proposition~6]{k8}.

For a retained key, put $Q=M-s$. At bias $s/M$, independence expresses the probability of $AY+BX>s$ as $N/M^{8+n}$ where
\[
 N=\sum_{\substack{0\le i\le8,\ 0\le j\le n\\ Ai+Bj>s}}
     \binom8i\binom nj s^{i+j}Q^{8+n-i-j},
 \qquad T=sM^{n+7}.
\]
Thus the exact numerical predicate is $T<N$. For example, the key $(1,1,3)$ at $n=2$ uses $M=10$ and $Q=7$. The strict winning event requires at least four successes among ten. The sum gives $N=3{,}503{,}892{,}816$ and $T=3{,}000{,}000{,}000$. Among all 480,600 retained keys, this one uniquely minimizes $N/T$ at $72997767/62500000$.

A unit's strictly ordered keys form a duplicate-free subset of the retained reference set. Their number equals the cardinality proved by canonical-owner counting, so the sets coincide and the lists agree in their common order. Matching arithmetic records to these keys gives the strict completed-event bound throughout the unit \cite[\S4]{methods}.

\clearpage
\section{Assembling the finite premise}

In Lean, \texttt{RetainedBound} asserts that for each $1\le n\le99$, membership of $(A,B,s)$ in the retained reference set implies the strict probability bound at the selector bias. Reference keys satisfy $s\ge1$ and $3s<M$, so this type needs no extra bias hypothesis.

Records of two private joint checks report exact specializations at ten multiplicities. The earlier run combined $n=3,\ldots,9$ (576 rows). The final run combined $n=2,3,16,64$ (6,455 rows). They share just the 31 rows at $n=3$, giving $576+6{,}455-31=7{,}000$ distinct retained rows. The supplement summarizes the private checks and gives the per-unit counts.

The saved $n=64$ records report that 23 slices of 256 rows and a last slice of 107 cover all 5,995 positions on the same ordered reference list. An earlier run kernel-checked 2,669 declarations, including the adjacent-slice joining rule. The final run imported that module under its recorded hash, compared the reused declarations with their original types and bodies, and kernel-checked the other 17,940 declarations. Lean loaded the 2,669 imported declarations without rechecking their types or bodies. Lean then applied the historical unit theorem to an arbitrary retained key at the exact $n=64$ specialization of \texttt{RetainedBound}. The selector object matches the one recorded for the conditional reduction.

\subsection{Scope of the recovered finite evidence}

The settled Batch 007 checkpoint records these disjoint groups of ordinary multiplicities.
\begin{center}
\begin{tabular}{lrr}
\toprule
Source of accepted unit evidence & Units & Retained endpoints\\
\midrule
Earlier units ($n=2,16,64,80,99$) & 5 & 29,841\\
Pilot units ($n=1,32$) & 2 & 1,560\\
Seven campaign batches & 92 & 449,199\\
\midrule
Total & 99 & 480,600\\
\bottomrule
\end{tabular}
\end{center}
The saved state has Gates A and B registered. Each of its seven saved batch records reports a joint Lean check of accepted units and their proof interfaces. The import with the most units combined 40 campaign units from the first three batches with seven earlier units.

\subsection{Gate C pending. Final validation of the census evidence}

Gate C checks the unit inventory, links the proofs and seven batch boundaries to the frozen sources, and tests compatibility of the analytic and finite inputs. It also checks provenance, rejection controls and resource records. Local checks verified the archive bytes and the settled ledger through the pre-tail capture. Later accounting records remain incomplete. Two local validation attempts on 1 December reached the 135-minute limit without a verdict. Validation and registration remain pending.

\subsection{Gate D pending. Checking the original-weight proof}

The final Lean build would use the assembled term of \texttt{RetainedBound} to prove exact-type wrappers for \texttt{original\_strict}, \texttt{original\_weak}, \texttt{binomial\_strict} and \texttt{binomial\_weak}. The first pair uses the Bernoulli-coordinate formulation and the second uses the count formulation. The intended final types retain the weight and probability hypotheses and discharge the finite premise.

The joint build still needs a clean replay, exact-type and rejection checks, and a transitive axiom audit. The 99-unit import has yet to be measured.

\clearpage
\section{Scope, further extensions, and assurance}

The result concerns eight copies of one nonnegative weight and an arbitrary positive number of copies of a second weight, with the bias and normalization specified in Section 1. The selector, the fixed-event argument and the finite-checking interface give reusable parts of the development. Another exceptional multiplicity would require its own analytic coverage, finite enumeration and assembly.

\subsection{Research standard, status and verification}

Under the author's \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), version 2.6, editorial edition 2 \cite{aimr}, the theorem remains a candidate. The public supplement contains no Lean code. Readers can obtain the upstream Berry--Esseen certificate at the pinned revision \cite{be}. Replaying the K8 development also requires its private Lean 4.19.0 backport and the full project archive. The supplement's \texttt{VERIFICATION.md} explains the available checks and their limits.

Robert Barritz takes responsibility. Codex assisted with Lean and ChatGPT with certificates. Claude reviewed earlier drafts. Corrections via \url{https://tally.so/r/XxVr7O}.


\begin{thebibliography}{9}
\raggedright\small
\bibitem{ms} A. Milojevi\'c and B. Sudakov, \emph{On the probability a weighted Bernoulli sum exceeds its mean}, \href{https://arxiv.org/abs/2606.30287v1}{arXiv:2606.30287v1}, 2026.
\bibitem{k8} R. Barritz, \emph{Mean exceedance for eight equal exceptional Bernoulli weights}, \href{https://doi.org/10.5281/zenodo.23953210}{doi:10.5281/zenodo.23953210}, 2026.
\bibitem{methods} R. Barritz, \emph{A conditional Lean reduction for two-class Bernoulli mean exceedance}, \href{https://doi.org/10.5281/zenodo.24258199}{doi:10.5281/zenodo.24258199}, 2026.
\bibitem{be} Y. Lin (maintainer), \emph{BerryEsseen}, Lean source, \href{https://github.com/CoolRmal/BerryEsseen/blob/31a959157333bb08802eeba1d1dcf500b16e6a6c/BerryEsseen/Certificates/ScalarFullH/Coverage.lean}{revision 31a9591, scalar coverage}.
\bibitem{tomar} T. S. Tomar, \emph{A certified upper bound for the beat the average game}, \href{https://hexagonmath.org/pdf/2611.00476v1}{Hexagon 2611.00476v1}, 2026, \S6. \href{https://doi.org/10.5281/zenodo.23716000}{Version 6 formal support}.
\bibitem{aimr} R. Barritz, \emph{AI Assisted Mathematical Research Public Release Standard}, version 2.6, editorial edition 2, \href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}, 2026.
\end{thebibliography}
\end{document}